\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=15pt]{geometry}
\usepackage{microtype,booktabs,tikz,xcolor,fancyhdr}
\usepackage{needspace}
\colorlet{ink}{black}
\colorlet{accent}{black}
\colorlet{soft}{black}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Choosing an Isometry Between Copies of One Compact Space},
  pdfauthor={Saman Farhat},
  pdfkeywords={computable structure theory, computably compact spaces,
    isometries, Medvedev degrees, effectively closed classes}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\N}{\mathbb N}
\newcommand{\Cantor}{2^{\N}}
\newcommand{\Words}{2^{<\N}}
\newcommand{\eps}{\varepsilon}
\newcommand{\up}{\upharpoonright}
\newcommand{\med}{\leq_{\mathrm M}}
\newcommand{\meq}{\equiv_{\mathrm M}}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Path}{\mathsf{Path}}
\newcommand{\Match}{\mathsf{Match}}
\newcommand{\SW}{\mathrm{sW}}
\newcommand{\W}{\mathrm W}
\newcommand{\LPO}{\mathsf{LPO}}
\newcommand{\wit}{\mathcal R}
\newcommand{\both}{\mathcal R_{\leftrightarrow}}
\newcommand{\degT}{\operatorname{deg}_{\mathrm T}}
\newcommand{\jump}{\mathbf{0}'}
\newcommand{\ind}{\chi}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\tikzset{twig/.style={draw=ink,line width=.75pt,line cap=round},
  choice/.style={draw=accent,line width=1.65pt,line cap=round},
  dot/.style={circle,fill=ink,inner sep=1.7pt},
  wordlabel/.style={inner sep=1.7pt,font=\small},
  note/.style={font=\small\sffamily,text=soft}}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}%
  \begingroup\centering
    {\bfseries\LARGE\@title\par}\vspace{9pt}
    {\large\@author\par}
  \endgroup\vspace{5pt}}
\makeatother

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Choosing an Isometry Between Copies of One Compact Space}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Choosing an Isometry Between Copies of One Compact Space},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Choosing an Isometry Between Copies of One Compact Space}{Saman Farhat}

\begin{abstract}
We construct a compact space $U$ of infinite binary sequences with
distance determined by the first differing bit. Given a program
deciding membership in an infinite binary tree, we produce a
computable copy $V$ of $U$. One algorithm turns any path through
the tree into an isometry, a distance-preserving bijection from $U$
onto $V$. Another extracts a path from any such isometry. Applied
in succession, they recover the original path. Conversely, finding
an isometry between any two computable copies of $U$ is equivalent
under uniform conversions to finding a path through some infinite
computable binary tree. These path sets are precisely the nonempty
effectively closed classes in Cantor space. This answers the
Medvedev-degree version of Downey and Melnikov's conjecture for
these classes. We also ask for one algorithm that matches $U$ to
every copy given only answers about which finite prefixes occur.
The ability to decide the halting problem is then necessary and
sufficient.
\end{abstract}
\begin{center}\footnotesize
\end{center}

\section{Choosing a match}\label{sec:intro}

Consider the two collections of infinite binary sequences in
Figure~\ref{fig:delay}. The longer two sequences agree at the
start, the closer they are. We want a distance-preserving
bijection between the collections. We call it an \emph{isometry}.

On each side take all sequences beginning with one of the three-bit
words shown. Their \emph{prefixes}, or finite initial segments, form a
tree. Each child adds one bit to its parent, starting from the empty
word at the root. A node with two children is a \emph{fork}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.07cm,y=.81cm]
\foreach \off/\titletext/\d in {0/First collection/0,7/Second collection/1}{
\begin{scope}[xshift=\off cm]
\node[note] at (0,.62) {\titletext};
\node[dot] at (0,0) {};
\foreach \a/\x in {0/-1.36,1/1.36}{
 \draw[twig] (0,0)--(\x,-1);
 \node[wordlabel,fill=white] at (\x,-1) {$\a$};
 \foreach \b/\t in {0/-.65,1/.65}{
   \pgfmathsetmacro{\xx}{\x+\t}
   \draw[twig] (\x,-1.17)--(\xx,-2);
   \node[wordlabel,fill=white] at (\xx,-2) {$\a\b$};
   \ifnum\a=\d
    \ifnum\b=0
     \foreach \z/\dx in {0/-.34,1/.34}{
       \draw[choice] (\xx,-2.2)--++(\dx,-.8);
       \node[wordlabel,text=accent] at (\xx+\dx,-3.28) {$\mathbf{\a\b\z}$};
     }
    \else
     \draw[twig] (\xx,-2.2)--++(0,-.8);
     \node[wordlabel] at (\xx,-3.28) {$\a\b0$};
    \fi
   \else
    \draw[twig] (\xx,-2.2)--++(0,-.8);
    \node[wordlabel] at (\xx,-3.28) {$\a\b0$};
   \fi
 }
}
\end{scope}}
\end{tikzpicture}
\caption{Both trees contain all four two-bit words. At the next
level, only $00$ on the left and $10$ on the right have two children.
The heavy edges mark these forks.}\label{fig:delay}
\end{figure}

Should we exchange the first bits? Through level two either choice
works. Now take a sequence beginning with $000$ and another beginning
with $001$. Their images must also agree for exactly two bits.
On the right this forces both images to begin with $10$. Thus $00$
must go to $10$. Exchanging the first bits and leaving the rest
alone gives an isometry.

We can delay the evidence as long as we please. Insert the same
number of zeros before the third bit of every sequence on both
sides. The fork moves down the tree but still forces the same
decision at the root.

What happens when we face such a choice again and again? Even with
the first collection fixed, finding a match can be as hard as finding
an infinite path through a tree whose membership we can decide.

\subsection{Spaces, trees and computations}\label{sec:def}

Write $\N=\{0,1,\ldots\}$. Cantor space $\Cantor$ consists of the
infinite binary sequences. We number positions starting at zero.
Set $d(x,x)=0$ and, for $x\ne y$, put
\[
 d(x,y)=2^{-k},\qquad k=\min\{j:x(j)\ne y(j)\}.
\]
Write $\Words$ for the finite binary words, $\eps$ for the empty
word, $|u|$ for the length of $u$, and $x\up n$ for the first $n$
bits of $x$. Juxtaposition denotes concatenation. We use $0^n$
for the word of $n$ zeros and $0^\omega$ for the infinite zero
sequence. The \emph{cylinder} $[u]$ consists of all sequences
extending $u$. Two sequences belong to the same length-$n$ cylinder
exactly when their distance is at most $2^{-n}$. This is why a match
in Figure~\ref{fig:delay} must respect the groupings by prefixes.

A \emph{binary tree} $T\subseteq\Words$ is closed under taking
prefixes. Its level $n$ consists of its words of length $n$. A node
$u$ has as children those of $u0,u1$ that belong to $T$. A node
without children is a \emph{dead end}. A \emph{path} through $T$ is a sequence all of
whose prefixes belong to $T$. Write $[T]$ for the set of paths,
also called the \emph{body} of $T$.

Every infinite binary tree has a path. At a node with infinitely
many descendants at least one child has infinitely many descendants.
Starting at the root, we can keep choosing such a child. The
argument gives no algorithm for deciding which child to choose.

A sequence is \emph{computable} if a program returns its $n$th
entry on input $n$. A tree is \emph{computable}, or
\emph{decidable}, if a program
answers every membership question about finite words. Such a program
is a \emph{decider}. Its number in a fixed effective
listing of programs is an \emph{index} for $T$. An
\emph{effectively closed class}, or $\Pi^0_1$ class, in $\Cantor$
is the body of a computable binary tree.

A set is \emph{closed} if it contains all its limit points. A
metric space is \emph{compact} if every sequence of its points has
a subsequence converging in the space. In $\Cantor$ we can choose
a subsequence that stabilizes bit by bit, so every closed subset
is compact. We call a closed subset \emph{perfect} if none of its
points is isolated, and \emph{nowhere dense} if it contains no
cylinder.

For closed $X\subseteq\Cantor$, call $u$ \emph{occupied} if some
point of $X$ begins with $u$. The occupied words form the
\emph{prefix tree}
\[
                       P_X=\{u:[u]\cap X\ne\varnothing\}.
\]
A tree is \emph{pruned} if every node has a child. The tree $P_X$
is pruned, and closedness gives $[P_X]=X$.
In passing from $T$ to $P_{[T]}$ we keep just the words that lie
on paths. Deciding membership in $T$ need not tell us how to decide
membership in $P_{[T]}$. Our input tree may have dead ends, while
the spaces we build will have decidable prefix trees.

A \emph{computable presentation} of a complete metric space gives
a numbered sequence of points, possibly with repetitions, and a
procedure approximating the distance between any two of them to
any prescribed precision. The sequence must be \emph{dense}, meaning
that every point can be approximated arbitrarily closely by its
members. We call them the \emph{dense points}. An \emph{$r$-net}
is a set containing a point within distance $r$ of each point of
the space. A compact space is
\emph{computably compact} in the given presentation if we can
compute from $n$ a finite $2^{-n}$-net of dense points.

For nonempty closed $X$ with decidable $P_X$, we use the following
presentation. List the occupied words by length and then
lexicographically. To each word assign a \emph{representative}
by always taking the least occupied child from that word on. The
representatives are dense, and reading their prefixes lets us
approximate distances. Those at level $n+1$ form a finite
$2^{-n}$-net, so the presentation is computably compact.

\subsection{The problem and the main theorem}

We call $X$ and $Y$ \emph{isometric}, or \emph{copies} of one
another, if there is an isometry from $X$ onto $Y$. Write $\Iso(X,Y)$
for the set of all such maps. In given presentations a \emph{name}
of an isometry answers a request $(i,n)$ with the index of a dense
point in $Y$ within $2^{-n}$ of the image of the $i$th dense point
in $X$. Since an isometry is continuous, these answers determine it
on the whole space.

\Needspace{7\baselineskip}
A \emph{mass problem} is a set of sequences, any member of which
is a solution. For a set of maps we use the set of their
names. Write $P\med Q$ if one algorithm turns any solution of $Q$
into a solution of $P$. It must produce each output entry after
finitely many queries to the input, and need only work on valid
solutions. If $P\med Q$ and $Q\med P$, we write $P\meq Q$ and say
that $P$ and $Q$ have the same \emph{Medvedev degree}. Conversions
are \emph{uniform} in a parameter if the same algorithms work when
supplied with that parameter.

If $X$ is computably compact and $Y$ is a computable copy, an
effectively closed class can code $\Iso(X,Y)$. Every isometry
has a code, and one algorithm computes the map from any code.
Downey and Melnikov \cite[Theorem~4.8]{DM} prove this result of
Melnikov and Nies. Downey and Melnikov \cite[Conjecture~4.15]{DM}
ask whether every effectively closed class can in turn be realized
as an isometry problem. We compare Medvedev degrees in Cantor
space. The class must be nonempty since two copies admit a match.

\Needspace{11\baselineskip}
\begin{theorem}\label{thm:main}
There is a nonempty closed set $U\subseteq\Cantor$ with decidable
prefix tree. It is perfect, nowhere dense and computably compact.
It has copies $(V_e)_{e\in\N}$ with the same properties. We can decide
membership in $P_{V_e}$ uniformly in $e$. Given an index for an
infinite computable binary tree $T$, we can compute $e$ such that
\[
                         \Iso(U,V_e)\meq [T].
\]
Both conversions are uniform in the index. Each path $p$ gives an
isometry of the whole Cantor space that exchanges $U$ and $V_e$ and
is its own inverse. Decoding its restriction to $U$ returns $p$.
\end{theorem}

Distinct paths give distinct isometries on $U$, although several
isometries may decode to the same path. By Lemma~\ref{lem:quotient},
even allowing arbitrary computable presentations of $U$ on both
sides gives exactly the degrees of nonempty effectively closed
classes in $\Cantor$.

\subsection{Where the construction comes from}

Melnikov and Nies \cite[Theorem~13]{MN} give a general bound on the
computational power needed to obtain one isometry between computable
presentations of a compact space. For the setting of computable
metric spaces see also Franklin, Goldbring and McNicholl \cite{FGM}.
To prescribe a degree we have to recover a solution of the given
problem from \emph{every} isometry.

In Miller's example \cite[Proposition~4.14]{DM}, a match computes a
sequence that is one on a given set of natural numbers and zero
on a second, disjoint set. Programs enumerate the two sets, and the
other bits are free. Section~\ref{sec:separator} explains why such
examples cannot give all the degrees in the theorem.

For discrete structures, Franklin and Turetsky \cite[Lemma~6]{FT}
assign a pair of elements to each word of a binary tree. Every
\emph{isomorphism}, a bijection preserving the relations in both
directions, exchanges the pair at the root and none at dead ends.
A parity condition forces an exchange at a node to continue at
exactly one child. Following the exchanges gives a path. Exchanging
just the pairs along a given path gives a map from which we read
back that path. Their statement uses \emph{Muchnik equivalence},
which allows the program to depend on the solution. Their proof
gives uniform procedures.

How can distances enforce a choice of child? The finite construction
of Jenner, K\"obler, McKenzie and Tor\'an \cite[Lemma~3.1, Figure~2]{JKMT}
simulates logical OR. It combines two pairs of colored trees into
one pair that matches exactly when at least one given pair matches.
In Section~\ref{sec:code} the number of children plays the role of
a color. We use it again in Section~\ref{sec:fixed} to keep the
pieces of $U$ in place.

Once $U$ is fixed, how much of a copy must we see before we can
commit to a match? Section~\ref{sec:selection} relates this question
to the symmetries of $U$. Section~\ref{sec:app} uses the action on
all of $\Cantor$ to compare membership tests on every cylinder.

\section{Encoding a path three bits at a time}\label{sec:code}

\subsection{Isometries and finite words}

We want to read a path from the choices an isometry makes at successive
forks. We first explain how to see those choices when all we have is
a name of the map.

An \emph{isomorphism} of rooted trees is a bijection between their
nodes that takes root to root and preserves the parent relation in both
directions. It may exchange left and right. Its \emph{table through
level $n$} gives the image of each word of length at most $n$.
Successive tables are \emph{compatible} if each extends the preceding
one. A tree isomorphism from a tree to itself is an \emph{automorphism}.

On the full binary tree $\Words$, we can describe an automorphism
$\pi$ by specifying a bit $\lambda(w)$ at each word $w$. A zero
keeps the two children in order and a one exchanges them. Writing
$\oplus$ for addition modulo two, we have
\[
        \pi(\eps)=\eps,\qquad
        \pi(wb)=\pi(w)(b\oplus\lambda(w)).
\]
We call $\lambda(w)$ the \emph{flip} at $w$ and list the flips by
length, then lexicographically. The images of the prefixes of $x$
determine a sequence $\widehat\pi(x)$ by
$\widehat\pi(x)\up n=\pi(x\up n)$. Since $\pi$ preserves the level at
which two paths separate, $\widehat\pi$ is an isometry of $\Cantor$.
We call an isometry of this whole space an \emph{ambient isometry}.

\begin{lemma}\label{lem:tables}
Let $X,Y$ be nonempty closed subsets of $\Cantor$ with decidable
prefix trees. An isometry $X\to Y$ determines an isomorphism
$P_X\to P_Y$, and conversely. One can compute the tables from a
name of the isometry and a name from the tables. One can also compute
flips extending the isometry to all of $\Cantor$. These procedures
are uniform in the two tree deciders.
\end{lemma}
\begin{proof}
Fix $n$. The relation $d(x,x')\leq 2^{-n}$ partitions $X$ into its
nonempty intersections with length-$n$ cylinders. An isometry onto
$Y$ carries these classes bijectively to the corresponding classes
in $Y$. Each class at level $n+1$ lies in its parent class at level
$n$, so the bijections preserve parents.

To find the image of an occupied word $w$, ask for the image of its
representative to within $2^{-|w|}$. Any answer has the correct first
$|w|$ bits. We can read these bits from the target representative
named in the answer.

Conversely, compatible tables give the successive prefixes of the
image of each $x\in X$. They specify a point of $Y$ since $Y$ is
closed. They preserve the first difference of any two sequences, and
inverting the tables gives an inverse on $Y$. To answer a request
for precision $2^{-n}$, look up the length-$n$ prefix of the source
point and return the representative of its image word.

Finally, at each occupied $w$, use the image of its least occupied
child to determine $\lambda(w)$. If both children occur, the other
image is then forced. Set the flip to zero at unoccupied words.
This completes the tables to an automorphism of $\Words$.
\end{proof}

For our isometric $X,Y$ we can also use the code of Downey and
Melnikov \cite[Definition~4.9]{DM}. Its $n$th row approximates
the first $n$ images. Use their level-$n$ representatives, with an
index bound including all representatives through level $n+1$.
Pairwise distances then have error at most $2^{1-n}$ by the triangle
inequality. Entries in a column agree for $n$ bits from row $n$ to
row $n+1$. Conversely, the required bound $2^{-n}$ on successive
distances guarantees this agreement. Column $i$ starts at row $i+1$,
so row $\max(n,i+1)$ already gives the first $n$ bits of that image.

\subsection{Two spaces for a given tree}

Fix a computable binary tree $T$. Deciding that $u\in T$ need
not tell us which child, if any, lies on a path. We build two
spaces over $u$ so that an isometry between them makes this
choice for us.

Read the input in three-bit blocks $abc$. At each block we keep a
\emph{state} $(u,i)$, a word and a bit. The first bit $a$ is free.
An isometry may keep its two values in order or exchange them.
The second bit $b$ proposes a step in $T$.
The number of choices for $c$ makes $b$ recognizable.

Let $X^i_u$ consist of the sequences that pass the following test at
every block, starting in state $(u,i)$. Here $bi$ denotes ordinary
multiplication.
\begin{equation}\label{eq:block}
\begin{array}{@{}lll@{}}
\toprule
\text{Current word}&\text{Allowed block }abc&\text{Next state}\\
\midrule
u\in T     &c\leq b                 &(ub,\ a\oplus bi)\\
u\notin T  &b\leq i\ \text{ and }\ c=0 &(u,i)\\
\bottomrule
\end{array}
\end{equation}
We write $X^i(T)=X^i_\eps$. While $u\in T$, both values of $b$ are
allowed, even if $ub\notin T$. In the latter case the next block
uses the second row, and the state stays fixed thereafter. This lets
us detect a step out of $T$ by comparing the two resulting spaces.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.91cm]
\node[wordlabel] (top) at (0,0) {$(u,i)$};
\foreach \a/\x/\lab in {0/-3.05/{i},1/3.05/{1\oplus i}}{
 \node[wordlabel] (a\a) at (\x,-.94) {$a=\a$};
 \draw[twig] (top)--(a\a);
 \node[wordlabel] (l\a) at (\x-1.33,-1.93) {$b=0$};
 \node[wordlabel] (r\a) at (\x+1.25,-1.93) {$b=1$};
 \draw[twig] (a\a)--(l\a);
 \draw[choice] (a\a)--(r\a);
 \draw[twig] (l\a)--++(0,-.93) node[dot]{} node[midway,left,wordlabel] {$0$};
 \foreach \c/\dx in {0/-.72,1/.72}{
    \draw[choice] (r\a)--++(\dx,-.93) node[dot,fill=accent]{};
    \node[wordlabel,text=accent] at (\x+1.25+\dx,-2.43) {$\c$};
 }
 \node[wordlabel] at (\x-1.33,-3.26) {$(u0,\a)$};
 \node[wordlabel,text=accent] at (\x+1.25,-3.26) {$(u1,\lab)$};
 \node[note] at (\x-1.33,-3.78) {one copy};
 \node[note] at (\x+1.25,-3.78) {two copies};
}
\end{tikzpicture}
\caption{The three bits of a block $abc$ at $u\in T$. For each
$a$, the branch $b=0$ allows only $c=0$. The branch $b=1$ forks,
and both values of $c$ give a copy of the same space of suffixes.
The labels below the last edges give the new states.}
\label{fig:block}
\end{figure}

\begin{lemma}\label{lem:closed}
Every $X^i_u$ is nonempty, closed, perfect and nowhere dense.
Its prefix tree is decidable uniformly in $u,i$ and the decider for $T$.
If $u\notin T$, the spaces $X^0_u$ and $X^1_u$ are not isometric.
\end{lemma}
\begin{proof}
Check each complete block using \eqref{eq:block}. If the word ends
partway through a block, the only possible failure is $b>i$ when
$u\notin T$ and $b$ has already been read. Every word that passes
extends to an infinite sequence by appending zeros. This gives a
decision procedure for the prefix tree. In particular the empty
word extends, and every rejected sequence has a rejected finite
prefix. Hence the space is nonempty and closed.

After any occupied prefix we can finish the current block and choose
the first bit of the next block either way. Thus no point is isolated.
At the same block boundary we can append $001$, which fails in both
rows. Every occupied cylinder therefore contains a smaller cylinder
disjoint from the space.

If $u\notin T$, the first two bits in state zero can only be $00$ or
$10$. In state one all four pairs occur. The prefix trees differ
already in the size of level two, so Lemma~\ref{lem:tables} rules out
an isometry.
\end{proof}

\subsection{Reading a path from a match}

Suppose an isometry takes the part of the source in one length-$m$
cylinder onto the part of the target in another. Deleting the two
prefixes multiplies distances on both sides by $2^m$. We therefore
have an isometry between the sets of remaining suffixes. At the end
of a block these sets are precisely the spaces given by the new
states.

Our aim is to keep the word the same on the two sides and the state
bits different. By Lemma~\ref{lem:closed}, the common word must then
belong to $T$.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:step}
Suppose $i\ne j$ and there is an isometry $X^i_u\to X^j_u$.
Then $u\in T$. Let $s$ be the image of the one-bit word $0$ in its
prefix table. Follow the source block $0b0$ with $b=1-s$.
The matched blocks lead to states with the same word $ub$ and
different bits.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:closed} gives $u\in T$. For each $a$, only the
branch $b=1$ forks in Figure~\ref{fig:block}. The table must
therefore preserve $b$. In particular, it sends $0b0$ to $sbc'$ for
some $c'$. The new words are both $ub$, and the new bits are $bi$
and $s\oplus bj$. Since $i\oplus j=1$ and $b=1-s$, we get
\[
             bi\oplus s\oplus bj=s\oplus b=1.
\]
Thus we follow the fork if $s=0$ and the single continuation if
$s=1$. The value of $c'$ plays no part in the new state.
\end{proof}

Start with an isometry $X^0(T)\to X^1(T)$. We keep two words, the
source prefix $w$ in the block construction and the path prefix $u$
in $T$. Initially both are empty. Read the last bit $s$ of the image
of $w0$, output $b=1-s$, and replace $w$ by $w0b0$ and $u$ by $ub$.

Why can we repeat this instruction? Lemma~\ref{lem:step} gives
opposite state bits at $ub$. The isometry on the remaining suffixes
then puts $ub$ in $T$ by Lemma~\ref{lem:closed}. This proves by
induction that every output prefix belongs to $T$. If we are given
the flips of an ambient extension, we simply read $s=\lambda(w)$.
In this form the decoder never queries $T$.

\smallskip
\noindent\textit{A dead end.}
Take $T=\{0^n:n\in\N\}\cup\{1\}$. Keeping the first bits in order
would give $s=0$ and send the decoder to $1$. This first step is
legal. At the next step, however, either choice would give an
isometry between opposite states at $10$ or $11$, both outside $T$.
Thus every match must exchange the first bits. Here the obstruction
to the first choice appears one block later.

\subsection{Building a match from a path}

Now let $p\in[T]$. We know what the decoder should see at step $k$.
To make it output $p(k)$ we need a flip of $1-p(k)$. We use this
flip wherever the second bits read so far agree with $p$. Once
they disagree, the two states will coincide, so we can leave the
remaining bits alone.

Write an arbitrary element of $\Cantor$ in blocks $a_k b_k c_k$,
$k\in\N$. Define $F_p$ by keeping $b_k,c_k$ and replacing $a_k$ by
\begin{equation}\label{eq:encode}
 a'_k=
 \begin{cases}
 a_k\oplus(1-p(k)),& b_0\cdots b_{k-1}=p\up k,\\
 a_k,&\text{otherwise}.
 \end{cases}
\end{equation}
At $k=0$ the two empty words agree. The decision to flip depends
only on $p$ and earlier input bits, so two sequences undergo the same
operation at their first difference. This preserves their distance.
The $b$ bits never change, so a second application undoes every flip.
Thus $F_p$ is an ambient isometry and an \emph{involution}, a map
equal to its own inverse.

\begin{lemma}\label{lem:encode}
The map $F_p$ exchanges $X^0(T)$ and $X^1(T)$. The decoder applied
to its restriction to $X^0(T)$ returns $p$.
\end{lemma}
\begin{proof}
Run \eqref{eq:block} on $x$ from $(\eps,0)$ and on $F_p(x)$ from
$(\eps,1)$. Suppose that the earlier second bits agree with $p\up k$
and the current state bits differ. This holds at $k=0$. Both tests
are at the word $p\up k\in T$, so both accept the current block
exactly when $c_k\leq b_k$. If they accept it, the two new state
bits have sum modulo two
\[
                           (1-p(k))\oplus b_k.
\]
This is one exactly when $b_k=p(k)$. In that case the induction
continues at $p\up(k+1)$. At the first disagreement the two bits
become equal and the two words are still the same. No further flip
occurs, so the tests agree from then on, even if the common word
lies outside $T$.

It follows that $x\in X^0(T)$ exactly when $F_p(x)\in X^1(T)$.
The involution property gives the exchange. Along the prefixes
chosen by the decoder, the flip at step $k$ is $1-p(k)$ whenever
the first $k$ output bits agree with $p$. Hence the next output is
$p(k)$, as required.
\end{proof}

\Needspace{11\baselineskip}
\begin{proposition}\label{prop:pair}
Uniformly in a computable binary tree $T$,
\[
                    \Iso(X^0(T),X^1(T))\meq[T].
\]
If $T$ has no path, the spaces are still nonempty but have no isometry
between them.
\end{proposition}
\begin{proof}
Given a name of an isometry, compute its tables by
Lemma~\ref{lem:tables} and iterate Lemma~\ref{lem:step}. Conversely,
a path computes the flips in \eqref{eq:encode}, and
Lemma~\ref{lem:encode} lets us restrict the resulting map to the
source. The tree decider supplies the prefix tests uniformly in both conversions.
If there is no path, the decoder rules out any isometry, while
Lemma~\ref{lem:closed} still gives two nonempty spaces.
\end{proof}

\section{One fixed compact space}\label{sec:fixed}

In Proposition~\ref{prop:pair} we built both spaces from $T$. To keep
the first space fixed, we would like to put all the spaces $X^0(T)$
side by side and change just one of them to $X^1(T)$. Two things
could go wrong. A tree without a path would give us a replacement
that fails to be a copy. Also, an isometry might send the piece we
changed to some other piece. We deal first with the list of trees
and then with the positions of the pieces.

\subsection{Listing nonempty classes}

A set is \emph{computably enumerable} if a program lists its
members, possibly with repetitions. To describe an effectively
closed class we enumerate \emph{forbidden words}. Each listed word
$v$ excludes $[v]$. For $[T]$ we can simply list the words outside
the decidable tree $T$.

We can tell when finitely many forbidden cylinders would cover
$\Cantor$. Brattka and Gherardi \cite[proof of Proposition~6.1]{BG}
use this test to stop just before the first cover. We skip the
offending word and continue reading the list.

\begin{lemma}\label{lem:list}
There is a uniformly decidable sequence of binary trees $(T_e)_{e\in\N}$
such that every $[T_e]$ is nonempty. Given an index for any infinite
computable binary tree $T$, we can obtain $e$ with $[T_e]=[T]$.
\end{lemma}
\begin{proof}
Number the programs that enumerate binary words. Process the outputs
of program $e$ one at a time, keeping a list of the words already
accepted as forbidden. When a new word is proposed, take $m$ to be
the greatest length among that word and the accepted words.
If every length-$m$ word has a prefix among them, skip the proposal.
Otherwise accept it. This is a finite test, since membership in
each of these cylinders is determined by the first $m$ bits.

At every finite stage some sequence survives. The sets of survivors
are closed and decreasing, so compactness gives a sequence that
survives all stages. If the original enumeration leaves even one
sequence uncovered, that sequence witnesses the failure of every
proposed cover. Then we accept the whole list.

We still need trees with decidable membership. Put $w$ in $T_e$
if no prefix of $w$ was accepted in the first $|w|$ steps of the
simulation. This test is uniform in $e,w$, and a shorter prefix
passes whenever $w$ passes. If $v$ is accepted at step $t$, all
extensions of $v$ of length at least $\max(t,|v|)$ are excluded.
Thus $v$ itself might remain in the tree, but no path can pass
through it. Conversely, every surviving sequence has all its
prefixes in $T_e$.

Given the index of an infinite computable $T$, produce the index $e$
of a program enumerating its complement. A path through $T$ survives
the entire list, so no word is skipped and $[T_e]=[T]$.
\end{proof}

For instance, if a program lists $0$ and then $1$, we accept $0$
and skip $1$. If it lists only $1$, we accept that word however late
it appears. The delay can affect which finite words belong to $T_e$
without changing the set of paths.

\Needspace{10\baselineskip}
\subsection{Keeping the pieces in place}

For a finite word $a$ put $aB=\{ax:x\in B\}$ when $B\subseteq\Cantor$.
We call $a_j=0^j10$ the \emph{address} of piece $j$. For a sequence
$B=(B_j)_{j\in\N}$ of nonempty closed sets, put
\[
        S(B)=\{0^\omega\}\ \cup\ \bigcup_{j\in\N}a_jB_j.
\]
The last zero in $a_j$ is what keeps the pieces in place. At $0^j$
the child $0^{j+1}$ has two occupied children, while $0^j1$ has only
one, namely $a_j$. An isomorphism between two such prefix trees fixes
the root. If it fixes $0^j$, the child counts force it to fix
$0^{j+1}$ and $0^j1$, hence also $a_j$. Induction fixes every
address, even when some of the attached spaces are isometric.

At the first address we put
\[
                 D=\{x\in\Cantor:(\forall k)\ x(2k+1)=0\}.
\]
The even positions are free. We shall use them in
Section~\ref{sec:degrees} to prescribe the information carried by an
individual isometry. Now set $U=S(B)$, where $B_0=D$ and
$B_{j+1}=X^0(T_j)$ for every $j$. For $V_e$ replace only $B_{e+1}$
by $X^1(T_e)$. Figure~\ref{fig:fixed} shows the case $e=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.2cm,y=.87cm]
\foreach \k/\prefix/\side/\addr/\piece in
{0/{\eps}/1/10/{D},1/0/01/010/{X^0(T_0)},2/00/001/0010/{X^0(T_1)}}{
 \node[wordlabel] (r\k) at (\k,0) {$\prefix$};
 \node[wordlabel] (s\k) at (\k,-.94) {$\side$};
 \node[wordlabel] (t\k) at (\k,-1.9) {$\addr$};
 \draw[twig] (r\k)--(s\k);
 \draw[twig] (s\k)--(t\k);
 \node[rounded corners=2pt,draw=ink,thin,fill=white,minimum width=2.12cm,
        minimum height=.60cm,inner sep=1pt] (box\k) at (\k,-2.78) {$\piece$};
 \draw[twig] (t\k)--(box\k);
}
\node[wordlabel] (r3) at (3,0) {$000$};
\foreach \i/\j in {0/1,1/2,2/3}{\draw[twig] (r\i)--(r\j);}
\draw[twig,dashed] (r3)--++(.45,0) node[right] {$\cdots$};
\draw[twig,dashed] (r3)--++(0,-.6) node[below] {$\vdots$};
\node[note] at (-.78,-2.78) {$U$};
\node[note] at (-.78,-3.86) {$V_0$};
\foreach \k/\piece in {0/D,1/{X^1(T_0)},2/{X^0(T_1)}}{
 \ifnum\k=1
  \node[rounded corners=2pt,draw=accent,line width=1.3pt,fill=white,
        minimum width=2.12cm,minimum height=.60cm,inner sep=1pt] (new\k)
        at (\k,-3.86) {$\piece$};
  \draw[choice,->] (box\k)--(new\k);
 \else
  \node[rounded corners=2pt,draw=ink,thin,fill=white,minimum width=2.12cm,
        minimum height=.60cm,inner sep=1pt] at (\k,-3.86) {$\piece$};
 \fi
}
\node[note,align=left] at (3.01,-2.78) {pieces in $U$};
\node[note,align=left] at (3.01,-3.86) {pieces in $V_0$};
\end{tikzpicture}
\caption{The first three addresses along the path $0^\omega$.
Passing from $U$ to $V_0$ changes the piece at $010$. Since a match
preserves the addresses, it must take $010X^0(T_0)$ onto
$010X^1(T_0)$.}\label{fig:fixed}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
To decide whether a word is occupied, look for its first one. Every
word of zeros occurs, as does $0^j1$ for every $j$. The bit after
this one, if present, must be zero. We have then read the address
$a_j$ and can test the rest of the word in the prefix tree of its
piece. Lemmas~\ref{lem:closed} and~\ref{lem:list} make this procedure
uniform in $e$ for $V_e$.

Each piece is closed. A convergent sequence visiting infinitely many
pieces has a subsequence whose addresses begin with increasingly
many zeros. Its limit is $0^\omega$, which we included in both spaces.
A sequence visiting only finitely many pieces lies in a finite union
of closed sets together with $\{0^\omega\}$. This proves closedness.

The free even bits of $D$ prevent isolated points there, and its
fixed odd bits exclude a subcylinder of every occupied cylinder.
Lemma~\ref{lem:closed} gives the same two properties inside each
other piece. The remaining point $0^\omega$ is approached by taking
one point from each successive piece. Each cylinder $[0^j]$ also contains
the missing cylinder $[0^j11]$, and $[0^j1]$ contains the same hole.
Thus both spaces are perfect and nowhere dense. Their decidable
prefix trees give computably compact presentations as in
Section~\ref{sec:def}.

For each $e$, choose any $p\in[T_e]$, which exists by
Lemma~\ref{lem:list}. On the whole cylinder $[a_{e+1}]$, apply
$F_p$ to the suffix following the address. Fix every point outside
the cylinder. For a point inside and a point outside, the first
difference is within the address and is unchanged. We have therefore
defined an ambient involution. By Lemma~\ref{lem:encode} it exchanges
$U$ and $V_e$.

Conversely, take any isometry $U\to V_e$ and compute its tables.
Since they preserve the addresses, the image of $a_{e+1}w$ begins
with $a_{e+1}$ for each occupied suffix $w$. Remove that address
from both words. The resulting tables give an isometry
$X^0(T_e)\to X^1(T_e)$, from which we read a path in $[T_e]$.
For the map built from $p$, we read back $p$ itself.

Finally, given the index for $T$, use Lemma~\ref{lem:list} to find
$e$ with $[T_e]=[T]$. This equality of path sets is all we need.
The two conversions on names are uniform in the given index.
\end{proof}

\smallskip
\noindent\textit{Why the distances matter.}
A \emph{homeomorphism} is a continuous bijection with continuous
inverse. There is a computable homeomorphism between $U$ and $V_e$
even when $[T_e]$ has no computable path. To map $\Cantor$ onto
either space, follow a forced child whenever there is only one, and
use the next input bit at each fork. Every path meets infinitely many
forks, since a last fork would leave the path isolated. Thus the
inverse can recover the entire input by recording the choices.
The prefix tree makes both procedures computable. Composing the
inverse for $U$ with the map onto $V_e$ gives the homeomorphism.
It can move the level at which two paths separate. An isometry must
preserve that level.

\subsection{A class beyond the separator examples}\label{sec:separator}

For disjoint computably enumerable sets $A,B\subseteq\N$, a
\emph{separator} is a sequence that is one on $A$ and zero on $B$,
with all other bits free. Write $\operatorname{Sep}(A,B)$ for the
class of these sequences. It is effectively closed, since each
violation is witnessed by one bit and an entry in one of the two
enumerations.

In Miller's construction, as given by Downey and Melnikov
\cite[Proposition~4.14]{DM}, every isometry between the two copies
computes a separator. The reverse conversion can be read from their
proof. For each $n$ there is a pair $u_n,v_n$ in the first copy and
a pair $u'_n,v'_n$ in the second. A separator tells us to match the
pairs in order for a one and in reverse order for a zero. If $n$
enters $A$, the construction marks $u_n$ and $u'_n$. If it enters
$B$, it marks $u_n$ and $v'_n$. Thus marks always correspond under
the prescribed matching. Send each added point to its counterpart
and match the points joining successive pairs in order. This preserves
the edge lengths, hence the distances defined by shortest paths.
The map on the dense points extends to the completions and is
computable from the separator.

To see why these examples do not exhaust the degrees in
Theorem~\ref{thm:main}, we use the positive-measure argument of
Simpson \cite[Lemma~7.2 and Theorem~7.5]{Simpson}. Give $\Cantor$
the probability measure obtained by tossing a fair coin independently
for each bit. Thus $[w]$ has measure $2^{-|w|}$.

\begin{example}\label{ex:positive}
For some $e$, the problem $\Iso(U,V_e)$ is not Medvedev equivalent
to any separator class.
\end{example}
\begin{proof}
We first remove all computable sequences while discarding at most
a quarter of the measure. Fix an effective list
$\varphi_0,\varphi_1,\ldots$ of the partial programs that take a
natural number and return a bit if they halt. Run their computations
in parallel. As soon as $\varphi_i$ gives answers on all inputs
$0,\ldots,i+2$, exclude the cylinder determined by those $i+3$
bits. Every computable sequence is excluded by a program computing
it. The remaining set $R$ has measure at least
\[
                    1-\sum_{i\ge0}2^{-(i+3)}=3/4.
\]
The forbidden words are computably enumerable. Since $R$ is nonempty,
the construction of Lemma~\ref{lem:list} gives a computable tree with
path set $R$.

Suppose one algorithm turns every member of $R$ into a separator of
$A,B$. Fix a position $n$. For each possible answer, enumerate the
cylinders on which the algorithm gives that answer at $n$. To do so,
simulate the algorithm on finite prefixes and keep each answer obtained
without reading beyond the prefix. The two resulting open sets are
disjoint and together cover $R$, so one has measure at least $3/8$.

Wait until a finite union for one answer has measure greater than
$1/4$, and output that answer. We can compute each finite measure
by counting words at the greatest length used. This search
terminates since $3/8>1/4$. At a position in $A\cup B$ the wrong bit
can occur only outside $R$, on a set of measure at most $1/4$.
Elsewhere either bit is allowed. This computes a separator.

A reduction in the other direction would now give a computable
member of $R$, a contradiction. Applying Theorem~\ref{thm:main}
to the tree for $R$ gives the claimed $e$.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Other presentations and individual maps}\label{sec:degrees}

So far we have used presentations in which we can read the bits of
each dense point. An arbitrary computable presentation of $U$ may
give us only distances. Two features of $U$ let us recover the
levels of its tree. There is a gap between consecutive distance
values, and we know how many occupied cylinders to look for.

\begin{lemma}\label{lem:quotient}
For any two computable presentations $M,N$ of $U$, the problem
$\Iso(M,N)$ is Medvedev equivalent to a nonempty effectively closed
class in Cantor space.
\end{lemma}
\begin{proof}
In $M$, group points at level $n$ by the relation
$d(x,y)\leq 2^{-n}$. An isometry to $U$ would identify these classes
with the occupied length-$n$ cylinders. We do not need to know such
an isometry. At level zero there is just one class. For $n\geq 1$,
distances larger than $2^{-n}$ are at least $2^{1-n}$. We can decide
the relation on dense points by approximating their distance until
we know on which side of the midpoint of this gap it lies.

Count the words of length $n$ in $P_U$. Scan the dense sequence of
$M$ in order, taking the first point of each new class, and stop
when we reach this count. Every class is open, so the scan ends.
Order the classes by the indices of these representatives. Comparing
each representative with those at level $n-1$ gives its parent for
$n>0$. Repeat the construction in $N$.

An isometry gives compatible tables of bijections of the two
systems of classes, preserving levels and parents. To recover a table
from a name, approximate the image of each representative to within
$2^{-n}$ at level $n$ and identify its class. Conversely, given the
tables and a source point, the image classes along its successive
levels are nested nonempty closed sets of diameter at most $2^{-n}$
at level $n$. Choosing one point from each gives a Cauchy sequence.
By completeness its limit is the unique point in their intersection.
The resulting map preserves distances, since the tables preserve
the first level of separation. Inverting the tables gives its inverse.
Returning the representative of the image class at the requested
level computes a name of the map.

To code the tables by bits, list at each $n$ all bijections through
level $n$ preserving levels and parents. We include those that may
later fail to extend, so the list is computable by finite search.
Use a block of at least one bit, long enough to index the list.
A binary sequence is a code if each block gives a valid index and
consecutive tables agree on their common levels. A violation is
detected on a finite prefix by checking its complete blocks.
The resulting class is effectively closed, and it is nonempty
because $M$ and $N$ are isometric.
\end{proof}

Lemma~\ref{lem:quotient} and Theorem~\ref{thm:main} give the
classification. The Medvedev degrees of isometry problems between
computable copies of $U$ are exactly those of nonempty effectively
closed classes in $\Cantor$. Already the pairs $(U,V_e)$ realize
every one of them.

We turn from the problem of finding a map to the information in a
particular map. An \emph{oracle} is a sequence whose entries a
program may query. We use binary oracles, encoding sequences of
natural numbers in binary when necessary. Write $p\leq_T Z$ if a
program with oracle $Z$ computes $p$. Two sequences have the same
\emph{Turing degree} if each computes the other. We write $\degT(Z)$
for the degree of $Z$.

A name of an isometry $F$ may contain extra information in its
choices of approximations. We therefore define $\degT(F)$ to be
the degree of its sequence of tables, with the classes ordered as in
Lemma~\ref{lem:quotient}. Every name computes these tables, and the
tables compute a name. For our prefix presentations we can also
label each class by the prefix of its representative.

\Needspace{12\baselineskip}
\begin{corollary}\label{cor:exact}
For $T$ and $e$ as in Theorem~\ref{thm:main},
\[
 \{\degT(F):F\in\Iso(U,V_e)\}
   =\{\degT(Z):(\exists p\in[T])\ p\leq_T Z\}.
\]
\end{corollary}
\begin{proof}
Every isometry computes a path by the decoder. For the other inclusion,
suppose $Z$ computes $p\in[T]$. Use $F_p$ on the suffix at $a_{e+1}$.
We can also record $Z$ in the map, using the piece we reserved at
$a_0=10$. On $10D$ change the even positions of the suffix $x\in D$
by the rule
\[
                  x(2k)\longmapsto x(2k)\oplus Z(k).
\]
Leave all other bits of this suffix and all remaining pieces fixed,
and fix $0^\omega$. Each change preserves the first difference within
its piece, and all addresses are unchanged. This gives an isometry
computable from $Z$. Reading the even positions after $10$ in the
image of $10\,0^\omega$ recovers $Z$ from its tables. Hence the map
has degree exactly $\degT(Z)$.
\end{proof}

\section{One algorithm for every copy}\label{sec:selection}

Fix an oracle $Z$. Suppose that for each computable copy of $U$
we want a $Z$-computable isometry from $U$ onto that copy. For the
moment we may choose a different program for each copy.

Call a Turing degree a \emph{PA degree} (for Peano arithmetic)
if it computes a member of every nonempty effectively closed class
in $\Cantor$ \cite[Section~2]{DR}. These are exactly the degrees
that suffice. Lemma~\ref{lem:quotient} gives sufficiency for each
copy, and the copies $V_e$ in Theorem~\ref{thm:main} give necessity.

What if we have to choose the program before we see the copy?
The answer depends on how we supply the copy to the program.

\subsection{Which finite symmetries extend?}

Fix a nonempty decidable pruned binary tree $P$. A \emph{copy} $Q$
of $P$ is a pruned binary tree isomorphic to $P$ as a rooted tree.
We supply $Q$ by its \emph{membership sequence}, the answers to
membership questions about words listed by length, then
lexicographically. This sequence may be noncomputable. A
\emph{selector} for $P$ is a single algorithm that reads the sequence
for any copy $Q$ and outputs compatible tables of an isomorphism
$P\to Q$. The algorithm may use a fixed oracle $Z$. It receives no
index for a program deciding $Q$.

The difficulty is knowing how much of $Q$ to inspect before committing
to a table through level $n$. Figure~\ref{fig:delay} shows how long
an apparent symmetry can persist. We shall see that the exact
information needed to make this decision concerns $P$ alone.

Write $P_{\le s}$ for the tree through level $s$ and $\Aut$ for
the set of automorphisms of a tree. A \emph{finite symmetry} through
level $n$ is an automorphism of $P_{\le n}$. For $s\ge n$, let
$g\up P_{\le n}$ denote the restriction of $g\in\Aut(P_{\le s})$
through level $n$, and put
\[
 G_{n,s}=\{g\up P_{\le n}:g\in\Aut(P_{\le s})\},\qquad
 G_n=\bigcap_{s\ge n} G_{n,s}.
\]
Thus $G_{n,s}$ consists of the finite symmetries that extend through
level $s$. For fixed $n$ these finite sets decrease and eventually
stabilize. If $g\in G_n$, its extensions to successive heights form
an infinite tree with finitely many children at each node.
Repeatedly choosing a child with infinitely many descendants gives
compatible extensions and hence an automorphism of $P$. Conversely,
any full automorphism restricts to a member of $G_n$.

Code finite tables by natural numbers. The set
\[
       E_P=\{(n,g):g\in G_n\}
\]
therefore records which finite symmetries extend to the entire
tree. Its complement is computably enumerable. An invalid table
fails a finite check, and any other failure is witnessed by some
$s$ with $g\notin G_{n,s}$.

We use an idea from Ventsov's work on choosing isomorphisms uniformly
\cite[Theorem~3]{Ventsov}. In the formulation of Downey, Hirschfeldt
and Khoussainov \cite[Theorem~2.5 and Corollary~2.6]{DHK}, finitely
many answers about a copy suffice for any finite part of the output.
For binary trees we can use the lengths of the words queried to
recover a stage at which $G_{n,s}$ has stabilized.

\Needspace{11\baselineskip}
\begin{theorem}\label{thm:select}
A selector for $P$ with oracle $Z$ exists if and only if $Z$ computes
the membership sequence of $E_P$. The same condition holds if the
selector need only work on computable copies given by membership
sequences.
\end{theorem}
\begin{proof}
Suppose first that $Z$ decides $E_P$. Compute $G_n$ by testing all
automorphisms of $P_{\le n}$, then search for the first $s\ge n$
such that $G_{n,s}=G_n$. This search terminates because the sets
stabilize. Merely finding two consecutive equal sets would leave open
the possibility that a symmetry disappears later.

List all isomorphisms $P_{\le s}\to Q_{\le s}$ and restrict them
through level $n$. We claim that this list consists exactly of the
tables through $n$ that extend to a full isomorphism. Every full
isomorphism contributes a table. To prove the converse, fix any
isomorphism $f:P\to Q$, which exists by the promise on $Q$. For
a listed map through $s$, follow it by $f^{-1}$ to obtain an
automorphism of $P_{\le s}$. Its restriction through $n$ belongs to
$G_{n,s}=G_n$, so that restriction extends to an automorphism of
$P$. Composing with $f$ extends the desired table.

The algorithm does not need $f$. At each new level it computes the
list just described and takes the first table extending its previous
choice. Such a table is present because the previous choice extends
to a full isomorphism.

Conversely, run a selector with oracle $Z$ on the copy $Q=P$ until
its table through level $n$ is complete. Let $s$ be the maximum of
$n$ and the lengths of the words queried so far. We show that this
$s$ works for \emph{every} member of $G_{n,s}$.

Take an arbitrary automorphism of $P_{\le s}$ and extend it to a
computable automorphism $h$ of $\Words$. At a node with just one
child in $P_{\le s}$, send the missing child to the missing child
of the image node. Use zero flips on all unused branches and at
depths at least $s$.

The image tree $Q'=h[P]$ is computable and agrees with $P$ through
level $s$. On input $Q'$ the selector receives the same answers to
all queries made before it completes the table through $n$. Thus
the two full outputs $f:P\to P$ and $f':P\to Q'$ agree through $n$.
The composition
\[
                            h^{-1}f'f^{-1}
\]
is an automorphism of $P$. Since $f'f^{-1}$ is the identity through
$n$, the composition agrees there with $h^{-1}$. Its inverse extends
the restriction of $h$ through $n$.

We have proved $G_{n,s}=G_n$. The run on $P$ computes $s$ from
$Z$, and a finite search computes $G_{n,s}$. This decides $E_P$.
The argument used the selector only on the computable copies $P$
and $Q'$.
\end{proof}

\subsection{The selector for the fixed space}

For a binary tree, the extension question has a local description.
Call a node of $P$ \emph{symmetric} if it has two children and the
two subtrees rooted at those children are isomorphic. Given $E_P$,
we can recognize such a node. Test all tables through the child
level that fix the node and exchange its children. An extendible
one gives an isomorphism of the two subtrees. Conversely, given
such an isomorphism, use it in one direction and its inverse in
the other, fixing the rest of $P$.

A symmetry test also suffices to build a selector. Suppose we have
matched two nodes whose rooted subtrees are isomorphic. A single
child has a forced image. At a symmetric node either order of the
children works. In the remaining case the two source subtrees
differ at some finite height, since isomorphisms at every height
would give a full one by finite branching. Search for such a height
and compare the target subtrees at that height. Exactly one order
works, and it must be the order of a full match of the rooted
subtrees. We can therefore continue down the tree.

Walker \cite[Definition~2.8 and Lemma~2.9]{Walker} uses this comparison
of branches for trees in directed graphs. Here we can find the
children of a target node by asking just two membership questions.

For the enumeration of partial binary programs in
Example~\ref{ex:positive}, let $K=\{i:\varphi_i(i)\text{ halts}\}$
be the \emph{halting set}. Write $\jump$ for its Turing degree.

\Needspace{11\baselineskip}
\begin{corollary}\label{cor:jump}
For $P=P_U$, the least degree of an oracle for a selector is $\jump$.
\end{corollary}
\begin{proof}
The halting set decides $E_P$ by asking whether a search for a
finite failure of extension halts. For the reverse reduction we
show how to read an answer about halting from the symmetry of a
single node.

Given $i$, compute an index $e$ for a program that lists the word
$1$ if $\varphi_i(i)$ halts and lists nothing else. The sequence
$0^\omega$ always survives, so Lemma~\ref{lem:list} accepts the
prohibition if it appears. Thus $[T_e]$ contains a path starting
with zero, and it contains a path starting with one exactly when
$i\notin K$.

At $a_{e+1}$ the piece in $U$ is $X^0(T_e)$. Its two children
correspond to $a=0$ and $a=1$ in Figure~\ref{fig:block}. An
exchange must preserve $b$ by the child counts. Since the initial state bit
is zero, the new state bit in \eqref{eq:block} is just $a$.
Consequently, over $b=0$ we need a match between $X^0_0$ and $X^1_0$,
and over $b=1$ we need two copies of a match between $X^0_1$ and
$X^1_1$, one for each continuation.

For either $b$, a match exists exactly when some path through
$T_e$ starts with $b$. The proofs of Lemmas~\ref{lem:step}
and~\ref{lem:encode} work from any starting word. Here we start
at $b$ and use the path bits after $b$. When both
matches exist, use them on the indicated continuations and their
inverses for the return exchange. Fix everything outside the piece.
Thus $a_{e+1}$ is symmetric exactly when $i\notin K$. The symmetry
test from $E_P$ decides $K$, and Theorem~\ref{thm:select} gives the
claim.
\end{proof}

The lower bound still holds if every input copy is computable.
A particular copy may be easy. For $P_U$ itself the identity works.
If we also supplied a program index, the two runs in the proof of
Theorem~\ref{thm:select} could differ before the first membership
query.

\subsection{What changes when the tree itself is the input?}
\label{sec:uniform}

There is a similar distinction on the path side of
Theorem~\ref{thm:main}. We used an index for $T$ to find an address
in $U$. Suppose we are given only the membership sequence of $T$.
Could some other construction still turn the path problem into
matching a copy to $U$?

To compare these tasks as the input varies, we use
\emph{Weihrauch reducibility} \cite[Definition~3.1 of the preprint]{BGP}.
A problem specifies the acceptable answers to each allowed input.
We write $F\leq_\W G$ if one algorithm turns an input of $F$ into
an input of $G$ and a second algorithm turns any valid answer to
this query into a solution of the original instance of $F$.
The second algorithm may also read the original input. If it can
work from the reply alone, the reduction is \emph{strong}, written
$F\leq_{\SW}G$. We use $\equiv$ with the corresponding subscript
for reducibility in both directions, and $<_\W$ when the reverse
reduction fails.

Let $\Path$ take the membership sequence of an infinite binary tree
to any path through it. For $\Match$ the input consists of the
membership sequences of two nonempty pruned binary trees whose
bodies are isometric. An answer is a sequence of flips defining an
ambient isometry taking the first body onto the second. In $\Match_U$
we fix the first tree to be $P_U$. All input sequences may be
noncomputable.

The form of the answer matters for a strong reduction. With the
input trees available, we can pass between tables and flips as in
Lemma~\ref{lem:tables}. The decoder in Section~\ref{sec:code} can
work from the flips alone. For the strict inequality in
Corollary~\ref{cor:search} we use a noncomputable input tree.

\Needspace{13\baselineskip}
\begin{corollary}\label{cor:search}
We have $\Match_U<_\W\Path$ and $\Match\equiv_{\SW}\Path$.
The latter equivalence still holds when both bodies must be perfect
and nowhere dense.
\end{corollary}
\begin{proof}
For either matching problem, build a binary tree of finite lists of
flips. The first $2^d-1$ flips determine the images of all words
through level $d$, since these flips are attached to the words of
length less than $d$. For a list of length $m$, take the largest
$d$ with $2^d-1\le m$. Accept the list if each word through level
$d$ belongs to the first tree exactly when its image belongs to the
second. Shortening the list retains all tests still required.
The promise of a match gives an infinite path, and any path is
itself a solution. This reduction is strong.

In the reverse direction, with both spaces free to vary, apply
\eqref{eq:block} to the given tree $T$. Deciding whether a word
occurs in either prefix tree takes only finitely many queries about
$T$. Lemma~\ref{lem:closed} gives perfect nowhere dense bodies, and
a path gives a match by Lemma~\ref{lem:encode}. From any returned
flip sequence the decoder produces a path without consulting $T$.
This proves the strong equivalence.

Now suppose $\Path\leq_\W\Match_U$. On any tree computable from
$K$, the first algorithm would produce a copy computable from $K$.
By Corollary~\ref{cor:jump} we could compute a table sequence from
$K$ and then obtain flips by Lemma~\ref{lem:tables}. The second
algorithm would thus have both its inputs computable from $K$.
It would follow that every infinite binary tree computable from
$K$ has a path computable from $K$.

For a contradiction, list the partial binary programs with oracle
$K$ as $\varphi_i^K$. Admit a word $w$ of length $n$ if, for every
$i<n$, whenever $\varphi_i^K(i)$ halts within $n$ steps, $w(i)$
differs from its output. The test is computable from $K$, and
shorter prefixes impose only earlier requirements with shorter
time bounds. Each position has at most one forbidden bit, so the
tree has words at every length. If $\varphi_i^K$ computed a path,
then for sufficiently large $n$ its own output at $i$ would be
forbidden at position $i$ of that path.
\end{proof}

\section{An application to Boolean tests}\label{sec:app}

A \emph{Boolean test} is a total function from $\Cantor$ to $\{0,1\}$.
Suppose we can answer a test $f$ by asking one question of a test
$g$. We now require the same two procedures to work after any finite
prefix has been specified. We allow the procedures to match the
source and target prefixes by one automorphism of the binary tree.

More precisely, a \emph{diligent reduction} from $f$ to $g$
\cite[Definition~1.1]{Local} consists of a computable automorphism
$\pi$ of $\Words$ and partial computable procedures $J,H$. For
every word $w$ and every $x\in[w]$ we require
\[
      J(w,x)\in[\pi(w)],\qquad H(w,x,g(J(w,x)))=f(x).
\]
Here $J$ chooses the query and $H$ uses the reply. The query may
depend on $w$, and $H$ need only handle the actual reply of $g$.

For a fixed computable $\pi$, write $x=wy$ and remove $\pi(w)$
from the front of the query. We are comparing the tests
$y\mapsto f(wy)$ and $z\mapsto g(\pi(w)z)$ by the same procedures
for all indices $w$. This is the indexed comparison in Trotta,
Valenti and de Paiva \cite[Definition~5.10]{TVP}, specialized to
these families. The companion paper \cite{Local} studies the order
obtained by allowing $\pi$ to vary. Here we ask what it takes to
find the programs witnessing a reduction.

Allow the programs for $\pi,J,H$ to read an oracle $Z$. A
\emph{witness} consists of their three indices followed by the bits
of $Z$. Write $\wit(f,g)$ for the set of these witnesses. An element
of $\both(f,g)$ gives two triples, one for each direction, followed
by the bits of a single oracle used by both triples.

Write $\ind_A$ for the test that returns one exactly on $A$.
The \emph{limited principle of omniscience} $\LPO$ returns one if
an input binary sequence contains a one, and zero otherwise.
Equivalently one can ask whether a sequence of natural numbers
contains a zero \cite[Section~6 of the preprint]{BGP}. To pass
from the latter test to ours, record zero occurrences as ones and
all other entries as zeros. For the reverse conversion, complement
the input bits.

\Needspace{15\baselineskip}
\begin{theorem}\label{thm:witness}
Let $T$ and $e$ be as in Theorem~\ref{thm:main}. Put $f=\ind_U$
and $g=\ind_{V_e}$. Then $f\equiv_\W g\equiv_\W\LPO$, while
\[
                 \wit(f,g)\meq\wit(g,f)\meq\both(f,g)\meq[T].
\]
The conversions are uniform in the index for $T$.
\end{theorem}
\begin{proof}
First consider ordinary Weihrauch reductions. For $A=U$ or $V_e$,
form the binary sequence whose $n$th bit is one if and only if
$x\up n$ is unoccupied in $A$. Since $A$ is closed, $\LPO$ on this
sequence detects exactly the points outside $A$. Complement its
answer to obtain $\ind_A(x)$.

Conversely, fix a computable point $a\in A$, for instance $0^\omega$.
Send $0^\omega$ to $a$.
If the first one in the input occurs at position $j$, search for an
unoccupied extension of $a\up(j+1)$ and pad that extension with zeros.
The search terminates by nowhere density and decidability of the
prefix tree. To compute output bit $n$ we need inspect only the first
$n$ input bits. If none is one, a first one at $j\ge n$ would still
leave bit $n$ equal to $a(n)$. The constructed point lies in $A$
exactly for the all-zero input. Complementing the membership reply
therefore gives $\LPO$.

Now take a diligent witness in either direction, and let $A$ be the
source set and $B$ the target set. We claim that if $w$ is occupied
in $A$, then $\pi(w)$ is occupied in $B$. Otherwise the query would
always return zero on $[w]$. Substituting this reply in $H$ would
compute $\ind_A$ throughout $[w]$ with the fixed oracle $Z$.

To see the contradiction, take $x\in A\cap[w]$. The computation
returning one at $x$ reads only finitely many bits of $x$. It must
give the same answer throughout some cylinder containing $x$ and
contained in $[w]$. That cylinder contains a point outside $A$ by
nowhere density. This proves the claim, even for a noncomputable $Z$.

The two prefix trees have the same finite number of occupied words
at each level because the spaces are isometric. Thus $\pi$ maps
the occupied words bijectively at every level. Compute its tables
using the witness, inverting them if the source is $V_e$.
Lemma~\ref{lem:tables} now gives a name of an isometry $U\to V_e$,
and Theorem~\ref{thm:main} recovers a path. From a witness
for both directions we simply take one triple and the common oracle.

Finally, take a path $p$ as the common oracle. Use the ambient
involution from Theorem~\ref{thm:main} and let $\pi$ be its action
on prefixes. On input $w,x$ ask about $\widehat\pi(x)$ and return
the reply unchanged. The query belongs to $[\pi(w)]$, and the
involution exchanges the two sets, so the same procedures work in
both directions. From the index of $T$ we can uniformly give the
programs for either witness or for the pair.
\end{proof}

Take the copy supplied by Example~\ref{ex:positive}. Each membership
test can be answered by one ordinary query to the other. Neither
diligent reduction is computable, since either would give a computable
member of $R$.

\end{document}